\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in,top=0.8in,bottom=0.8in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Closed affine manifolds whose geodesics run forever in one direction},pdfauthor={Vamshi Jandhyala}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{maincor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\newtheorem{example}[lemma]{Example}
\theoremstyle{remark}

\newtheorem{question}[lemma]{Question}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Mt}{\widetilde M}
\newcommand{\dev}{D}

\title{Closed affine manifolds whose geodesics\\ run forever in one direction}
\author{Vamshi Jandhyala}
\date{2 January 2027. Preprint; not peer reviewed}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
Call a closed affine manifold one-sided if every nonconstant maximal affine geodesic is defined on a parameter
interval that is unbounded in at least one direction. Complete manifolds and Hopf manifolds are one-sided. We show
that a one-sided closed affine manifold is either complete, or the image of its developing map misses a nonempty
closed convex set preserved by the holonomy; when the developing map is not injective, that set is an affine
subspace of codimension two. In particular a one-sided closed affine manifold whose developing map is onto is
complete. An averaging argument then gives Euler characteristic zero in positive dimension, so Chern's conjecture holds for one-sided
manifolds; equivalently, a closed affine manifold of positive dimension with nonzero Euler characteristic has a nonconstant geodesic bounded
at both ends. We also show that in such a manifold, for any Riemannian metric, some point has directions of nearest
geodesic failure that balance, in the sense that zero lies in the relative interior of their convex hull. A
noncompact example shows that compactness is needed for the structure theorem.
\end{abstract}

\section{Introduction}

An affine manifold is a manifold with an atlas whose changes of coordinates are affine maps of $\R^n$. Straight
lines make sense in each chart and match across charts, together with their affine parameters, so an affine manifold
has geodesics, and each of them has a well defined maximal interval of parameters. In 1955 Chern asked whether the
Euler characteristic of every closed affine manifold is zero. The question is still open in general; the lecture notes
of Arias Abad and V\'elez V\'asquez~\cite{AV18} and the roadmap of L\"oh and Raptis~\cite{LR23} describe its status.

In dimension two Benz\'ecri~\cite{Ben59,Ben60} showed that the torus and the Klein bottle are the only closed surfaces
with an affine structure, and Milnor's inequality~\cite{Mil58} gives the same conclusion for flat connections on
surface tangent bundles. In every dimension Kostant and Sullivan~\cite{KS75} proved the conjecture for
\emph{complete} manifolds, those in which every geodesic is defined on all of $\R$. Later results replace completeness
by conditions on the holonomy: amenable holonomy, or more generally a finite extension of a free product of amenable
groups (Hirsch and Thurston~\cite{HT75}; Kim and Lee~\cite{KL93} show that a projectively flat manifold with amenable
fundamental group has $\chi\ge0$, with equality when in addition the developing map is injective and the fundamental
group is infinite), holonomy preserving a probability measure on projective space (Jo and Kim~\cite{JK02}), linear
holonomy in $SL(n,\R)$, that is, a parallel volume form (Klingler~\cite{Kli17}), and injective holonomy containing a
pure translation on an aspherical manifold (Bucher, Connell and Lafont~\cite{BCL18}). When the holonomy fixes a point,
the manifold is called radiant and the Euler vector field shows $\chi=0$ (see~\cite{JK02}). Smillie~\cite{Smi77}
showed that the torsion-free hypothesis cannot be dropped.

This note returns to the geodesics. The simplest incomplete closed affine manifold shows the behaviour we study.

\begin{example}[Hopf manifolds]\label{ex:hopf}
Let $n\ge2$ and let $M$ be the quotient of $\R^n\setminus\{0\}$ by the group generated by $x\mapsto 2x$. It is
homeomorphic to $S^{n-1}\times S^1$. It is not complete: the path $t\mapsto(1-t)x$ reaches the missing point at $t=1$
and cannot be continued. But every line loses at most one point, so every maximal geodesic of $M$ runs for all time in
at least one direction.
\end{example}

We call a closed affine manifold \emph{one-sided} if every nonconstant maximal affine geodesic has a parameter
interval that is unbounded in at least one direction. Write $\dev\colon\Mt\to\R^n$ for a developing map on the
universal cover and $h$ for the holonomy (Section~\ref{sec:setting}).

\begin{theorem}\label{thm:structure}
Let $M$ be a connected closed affine manifold of dimension $n\ge1$ that is one-sided and not complete. Then
$K=\R^n\setminus\dev(\Mt)$ is a nonempty closed convex set with $h(\gamma)K=K$ for every $\gamma\in\pi_1(M)$. If
$\dev$ is not injective, then $K$ is an affine subspace of codimension two.
\end{theorem}

For the Hopf manifold $K$ is the origin. The proof shows more than convexity: every point of $\Mt$ lies in an open set
that $\dev$ maps bijectively onto an open half-space. Two consequences follow at once.

\begin{maincor}\label{cor:onto}
A connected closed one-sided affine manifold whose developing map is onto is complete.
\end{maincor}

\begin{maincor}\label{cor:chi}
A connected closed one-sided affine manifold of positive dimension has Euler characteristic zero. Equivalently, a
closed affine manifold of positive dimension with $\chi(M)\ne0$ has a nonconstant geodesic whose maximal parameter interval is bounded at
both ends.
\end{maincor}

Corollary~\ref{cor:chi} follows from Theorem~\ref{thm:structure} by the Kostant--Sullivan theorem in the complete case
and, otherwise, by an averaging argument (Proposition~\ref{prop:convex}): if the developing image misses a nonempty
holonomy-invariant convex set, the vectors pointing away from that set patch to a nowhere-zero vector field. That
argument is the classical one for radiant manifolds and we claim no novelty for it. The content of the corollary is
that in an incomplete manifold one-sidedness, a condition on geodesics alone, forces the omitted convex set.

The structure theorem needs compactness. Example~\ref{ex:noncompact} is a noncompact one-sided affine surface whose
developing map is onto and not injective. Example~\ref{ex:quadrant}, a torus, shows that one-sidedness is not
necessary for $\chi=0$.

For manifolds that are not one-sided we prove a second, pointwise statement. Fix a continuous Riemannian metric $g$
on $M$ and a point $x$. The tangent vectors $v$ at $x$ whose geodesic is defined on $[0,1]$ form an open set
containing zero; let $r_x$ be the $g_x$-radius of the largest open ball about zero inside it. When $r_x<\infty$ some
vectors on the sphere of radius $r_x$ have geodesics that fail exactly at time $1$; call their directions the
\emph{nearest failure directions} at $x$ (Definition~\ref{def:failure}).

\begin{theorem}\label{thm:balanced}
Let $M$ be a connected closed affine manifold of dimension $n\ge1$ with $\chi(M)\ne0$, and let $g$ be any continuous
Riemannian metric on $M$. Then there are a point $x\in M$ with $0<r_x<\infty$ and nearest failure directions
$u_0,\dots,u_k$ at $x$, with $1\le k\le n$, such that
\begin{enumerate}
\item the vectors $u_0,\dots,u_k$ are affinely independent and zero lies in the relative interior of their convex hull;
\item for each $i\ne j$ the exponential map at $x$ carries the open segment between $r_xu_i$ and $r_xu_j$ in $T_xM$ onto a nonconstant
geodesic of $M$ whose maximal parameter interval is bounded at both ends;
\item some pair satisfies $g_x(u_i,u_j)\le -1/k$, so that its angle is at least $\arccos(-1/n)$.
\end{enumerate}
\end{theorem}

Part (2) gives the second form of Corollary~\ref{cor:chi} directly, without Theorem~\ref{thm:structure}. The two
proofs share one observation, drawn in Figure~\ref{fig:chord}: the chord joining two nearest failure points develops
to a geodesic that fails at both ends. For Theorem~\ref{thm:structure} this means that an incomplete one-sided manifold has a
single nearest failure point at each point of $\Mt$, which makes the failure radius a function with unit gradient;
a maximum argument then grows each ball of existence into a half-space. For Theorem~\ref{thm:balanced} it means that
if no point has a balanced configuration, separating covectors patch to a nowhere-zero field.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.35]
  \draw[thick] (0,0) circle (1.5);
  \fill[black] (0,0) circle (0.035) node[below left] {$q$};
  \coordinate (A) at (120:1.5);
  \coordinate (B) at (-10:1.5);
  \foreach \P in {A,B} {\fill[red!75!black] (\P) circle (0.055); \draw[->,gray] (0,0) -- (\P);}
  \node[above left] at (A) {$w_1$};
  \node[right] at (B) {$w_2$};
  \draw[very thick,blue!70!black] (A) -- (B);
  \node[blue!70!black] at (0.55,0.75) {chord};
  \begin{scope}[xshift=4.6cm]
  \fill[blue!8] (-1.7,-1.55) rectangle (1.9,1.9);
  \draw[thick,blue!60!black] (-1.7,-1.55) -- (1.9,-1.55);
  \fill[red!75!black] (0,-1.55) circle (0.055) node[below] {$w$};
  \foreach \t/\r in {0/0.5,0.5/1.0,1.2/1.7} {\draw (0,-1.55+\r) circle (\r); \fill (0,-1.55+\r) circle (0.03);}
  \draw[->,gray] (0,-1.05) -- (0,-0.35) node[midway,right] {$N$};
  \node at (1.15,1.55) {$\{N\cdot(y-w)>0\}$};
  \end{scope}
\end{tikzpicture}
\caption{Left: if a ball of existence about $q=\dev(z)$ has two nearest failure points, the chord between them
develops to a geodesic that fails at both ends. Right: in an incomplete one-sided manifold the failure point $w$ is unique, and the
balls of existence centred along the normal $N$ at distance equal to their radius from $w$ exhaust an open half-space.}
\label{fig:chord}
\end{figure}

\subsection*{Relation to other work}
We found no statement of Theorem~\ref{thm:structure} beyond dimension two, of Corollary~\ref{cor:chi}, Theorem~\ref{thm:balanced} or of the
one-sided hypothesis in the literature cited here, or in searches made on 1 and 2 January 2027 of arXiv, MathOverflow and
Mathematics Stack Exchange, and of the places where AI-assisted preprints now appear first (GitHub repositories, Zenodo,
the Hexagon archive and the Left to Solve proof repository). The ingredients, and some special cases, have precedents.

The closest is Fried's work on closed incomplete similarity manifolds~\cite[pp.~578--579]{Fri80}: with the metric given
by the largest disc on which the exponential map is defined, he finds a unique shortest vector on which it is undefined,
and shows that each point of the universal cover has an affine half-space neighbourhood. Here one-sidedness takes the place of the similarity structure in giving
uniqueness. Choi~\cite[Corollary~1.5]{Cho99} shows that a Lie group with a left-invariant affine structure is either
$(n-1)$-convex or has universal cover affinely diffeomorphic to the universal cover of the complement of a closed convex
set, a conclusion of the same shape as Theorem~\ref{thm:structure} under different hypotheses. In dimension two, Theorem~\ref{thm:structure}
and Corollary~\ref{cor:onto} also follow from the classification of affine two-tori~\cite[Theorem~5.1]{Bau11}, since a
closed affine surface is a torus or a Klein bottle~\cite{Ben59}: the
universal cover is the plane, a half-plane, a quadrant or the universal cover of the punctured plane, the quadrant is
not one-sided (Example~\ref{ex:quadrant}), and a Klein bottle is handled by its orientable double cover. Zhang~\cite{Zha26}
uses a related device, the largest disc on which a line lifts, to prove completeness of compact flat holomorphic
Riemannian threefolds.

In Lemma~\ref{lem:grow}, that a function with unit gradient grows at unit rate along its gradient lines is the
Euclidean case of Caffarelli and Crandall~\cite[Lemma~2.2]{CC10}, and growing nested balls into a half-space is the
classical argument of Bunt and Motzkin that Chebyshev sets are convex (see the survey~\cite{FM15}). What is added here
is that the balls are balls of existence of branches, which must be continued from one ball to the next. The largest ball inside the
domain of the exponential map, and the continuity of its radius, appear in Goldman's treatment of incomplete
similarity manifolds~\cite[Definition 11.4.7, Exercise 11.4.8 and Lemma 11.4.9]{Gol21}, where the metric is the flat one
pulled back by the developing map, and the maximal star-shaped domain of the exponential map is Alexandre's visible
set~\cite[Proposition 2.5]{Ale20}. Separating a set of nearest directions from zero by an open half-space and
patching the separating fields with a partition of unity is the argument of Grove and Shiohama's critical point theory
for distance functions~\cite[Isotopy Lemma 1.4]{Che91}, and the balanced condition of Theorem~\ref{thm:balanced}(1) is
the criterion for a critical point of the distance to a compact set in Euclidean space~\cite[\S2.2]{CCL09}; here the
obstacle is not fixed but varies with the point, as the complement of the domain of the exponential map. Part~(3) of Theorem~\ref{thm:balanced} is a form of Jung's
theorem~\cite{Jun01}. Fried, Goldman and Hirsch showed that a fixed point of the holonomy of a closed affine manifold
lies outside the developing image (as quoted in~\cite{JK02}); in the radiant case this gives a point of the omitted set
$K$ of Theorem~\ref{thm:structure}; this proves $K\ne\varnothing$ but does not in general determine $K$. Wan~\cite{Wan27} has recently constructed a closed affine three-manifold with
positive simplicial volume, incomplete and with surjective developing map; by Corollary~\ref{cor:onto}, if that
construction is correct, the manifold has a geodesic bounded at both ends. Cocos~\cite{Coc15} claims a proof of the
full conjecture; that preprint has been revised many times and, as far as we know, has not been refereed, and nothing
here depends on it.

\section{Setting}\label{sec:setting}

Throughout, $M$ is a connected affine manifold of dimension $n\ge1$ without boundary, $p\colon X=\Mt\to M$ its
universal covering with the pulled back affine structure, and $\dev\colon X\to V$ a developing map into the affine
space $V=\R^n$. So $\dev$ is a local diffeomorphism that is affine in every affine chart, and there is a holonomy
homomorphism $h\colon\pi_1(M)\to\mathrm{Aff}(V)$ with $\dev\circ\gamma=h(\gamma)\circ\dev$ for every deck
transformation $\gamma$~\cite{Gol22}. In particular $\dev(X)$ and its complement are holonomy invariant. An affine
geodesic is a curve that is straight with constant speed in every affine chart; a geodesic of $X$ starting at $z$ with
velocity $v$ develops to the line $t\mapsto\dev(z)+t\,d\dev_z(v)$. We fix a Euclidean norm $|\cdot|$ on $V$; it need not
be invariant under the holonomy.

A \emph{branch} on an open set $U\subset V$ is a continuous map $s\colon U\to X$ with $\dev\circ s=\mathrm{id}_U$.
Its image is open, since $s$ is a local inverse of the local diffeomorphism $\dev$, and $s\circ\dev=\mathrm{id}$ on it.

\begin{lemma}\label{lem:agree}
Two branches on open sets $U_1,U_2$ that agree at one point of a connected open set $U\subset U_1\cap U_2$ agree on
all of $U$. A branch on $V$ exists only if $\dev$ is a diffeomorphism onto $V$.
\end{lemma}

\begin{proof}
The set where they agree is closed in $U$ because $X$ is Hausdorff, and open because $\dev$ is injective near each
point of $X$. If $s$ is a branch on $V$, its image is open, and closed as the set where the continuous maps
$s\circ\dev$ and $\mathrm{id}_X$ agree; so $s$ is onto, and $\dev$ is a diffeomorphism with inverse $s$.
\end{proof}

For $z\in X$ with $q=\dev(z)$, let $E_z$ be the set of $y\in V$ such that the closed segment $[q,y]$ has a lift to $X$
starting at $z$, that is, a path $c$ with $c(0)=z$ and $\dev\circ c$ the affine parametrisation of $[q,y]$. Such a lift
is unique, since two lifts agree on a set that is open and closed in $[0,1]$. Its projection to $M$ is the geodesic of
$M$ with the corresponding initial velocity, and conversely a geodesic of $M$ defined on $[0,1]$ lifts through $z$ by
path lifting for $p$ and develops to the segment; so $E_z$ is the developed image of the domain of the exponential map
at $z$.

\begin{lemma}\label{lem:open}
The set $\{(z,y):y\in E_z\}$ is open in $X\times V$, and the endpoint of the lift is a continuous function of $(z,y)$
on it. In particular $E_z$ is open and star-shaped about $\dev(z)$, and the endpoint map $s_z\colon E_z\to X$ is a
branch with $s_z(\dev(z))=z$. If $E_z=V$ for some $z$, then $\dev$ is a diffeomorphism onto $V$ and $M$ is complete.
\end{lemma}

\begin{proof}
Cover the lift of $[q,y]$ by finitely many open sets of $X$ on which $\dev$ is injective, and subdivide $[0,1]$ so that
consecutive closed subintervals lie in consecutive sets of the cover, so the lift at each subdivision point lies in
the intersection of the two sets. For $(z',y')$ close to $(z,y)$ the developed segment $[\dev(z'),y']$ stays, piece by
piece, inside the developed images of the same sets, and each developed subdivision point stays in the developed image
of the corresponding intersection, by compactness of the subintervals and since there are finitely many of them. The
inverses of $\dev$ on two consecutive sets therefore agree at the subdivision point between them, and composing them
gives a lift starting at $z'$ whose endpoint depends continuously on $(z',y')$. If $E_z=V$, then $s_z$ is a branch on $V$, and Lemma~\ref{lem:agree} applies; every line
then lifts in full, so every geodesic of $M$ is defined on $\R$.
\end{proof}

Conversely, if $M$ is complete then every segment lifts and $E_z=V$. So \emph{$M$ is complete exactly when $\dev$ is
a diffeomorphism onto $V$}, and for an incomplete $M$ every
\[
 r(z)=\operatorname{dist}\bigl(\dev(z),\,V\setminus E_z\bigr)
\]
is positive and finite. Write $B_z$ for the open ball of radius $r(z)$ about $\dev(z)$; the branch $s_z$ is defined
on it. A point $w\in V\setminus E_z$ with $|w-\dev(z)|=r(z)$ is a \emph{nearest failure point} of $z$; there is at least
one, since $V\setminus E_z$ is closed and nonempty.

\begin{lemma}\label{lem:fail}
Let $w$ be a nearest failure point of $z$. There is no branch on a convex open set $W\ni w$ that agrees with $s_z$ at a
point of $W\cap B_z$.
\end{lemma}

\begin{proof}
Such a branch would agree with $s_z$ on the convex set $W\cap B_z$ by Lemma~\ref{lem:agree}, and together they would
lift the segment from $\dev(z)$ to $w$ through $z$, so $w\in E_z$.
\end{proof}

\begin{lemma}\label{lem:chord}
Let $w_1\ne w_2$ be nearest failure points of $z$. Then the open segment $(w_1,w_2)$ lies in $B_z$, and the geodesic
of $M$ obtained by projecting $t\mapsto s_z\bigl(w_1+t(w_2-w_1)\bigr)$, $0<t<1$, is nonconstant and has maximal
parameter interval $(0,1)$.
\end{lemma}

\begin{proof}
Both points lie on the sphere of radius $r(z)$ about $\dev(z)$, so the open chord lies in the open ball and $s_z$
lifts it. Suppose the lifted geodesic could be continued past $t=1$. Then the lift converges as $t\to1$ to a point
$\tilde w$ with $\dev(\tilde w)=w_2$, and an inverse of $\dev$ near $\tilde w$, defined on a small ball about $w_2$,
agrees with $s_z$ at points of the chord close to $w_2$. This contradicts Lemma~\ref{lem:fail}. The same holds at
$t=0$. A continuation of the projected geodesic in $M$ lifts, by path lifting for $p$, to a continuation of the lift,
so the geodesic of $M$ has maximal interval $(0,1)$ as well.
\end{proof}

\section{Half-spaces of existence}\label{sec:halfspace}

In this section $M$ is a connected affine manifold without boundary, not necessarily compact, that is one-sided and
not complete. So every $r(z)$ is finite, and by Lemma~\ref{lem:chord} \emph{each $z$ has exactly one nearest failure
point}, which we call $w(z)$. Put $N(z)=(\dev(z)-w(z))/r(z)$, a unit vector.

\begin{lemma}\label{lem:gradient}
The functions $r$ and $w$ are continuous on $X$. For every $z$, the function $\rho=r\circ s_z$ is continuously
differentiable on $B_z$, and its gradient at $y$ is the unit vector $N(s_z(y))$.
\end{lemma}

\begin{proof}
Let $q=\dev(z)$ and $q'\in B_z$, $z'=s_z(q')$. The branch $s_z$ restricted to the ball of radius $r(z)-|q'-q|$ about
$q'$ agrees with $s_{z'}$ at $q'$, so that ball lies in $E_{z'}$, which gives $r(z')\ge r(z)-|q'-q|$. If the ball $B_{z'}$ contained $w(z)$, then
$s_{z'}$, which agrees with $s_z$ at $q'$, would be a branch on a ball about $w(z)$ contradicting
Lemma~\ref{lem:fail}. Hence
\begin{equation}\label{eq:radius}
 r(z)-|q'-q|\ \le\ r(z')\ \le\ |q'-w(z)| .
\end{equation}
Applied at each point $y\in B_z$, with $s_z$ and $s_{s_z(y)}$ agreeing on the convex set $B_z\cap B_{s_z(y)}$ by Lemma~\ref{lem:agree}, this shows that $\rho$ is $1$-Lipschitz near every point of $B_z$, hence $1$-Lipschitz on the convex set $B_z$; and $r$ is continuous on $X$, since $s_z(B_z)$ is a neighbourhood of $z$ on which
$r=\rho\circ\dev$. The same argument with the roles of $z$ and $z'$ exchanged, using the common point $q'$ of $B_z$
and $B_{z'}$, gives $r(z)\le|q-w(z')|$.

For continuity of $w$, let $z_j\to z$. The points $w(z_j)$ stay bounded, since $|w(z_j)-\dev(z_j)|=r(z_j)\to r(z)$.
If $w^*$ is a limit of a subsequence and $w^*\in E_z$, then by Lemma~\ref{lem:open} $w(z_j)\in E_{z_j}$ for large $j$
in that subsequence, which is false. So $w^*\notin E_z$ and $|w^*-q|=r(z)$, and uniqueness gives $w^*=w(z)$.

Now write $q'=q+d$. Squaring the upper bound in~\eqref{eq:radius} and the bound $r(z)\le|q-w(z')|=|q'-w(z')-d|$, and
using $|q-w(z)|=r(z)$ and $|q'-w(z')|=r(z')$, we obtain
\[
 2\,(q-w(z'))\cdot d+|d|^2\ \le\ r(z')^2-r(z)^2\ \le\ 2\,(q-w(z))\cdot d+|d|^2 .
\]
As $d\to0$ we have $w(z')\to w(z)$, so $\rho^2$ is differentiable at $q$ with gradient $2(q-w(z))$, and $\rho$ has
gradient $(q-w(z))/r(z)=N(z)$. Applying this at every point of $B_z$, where $s_z$ agrees near $y$ with $s_{s_z(y)}$ by
Lemma~\ref{lem:agree}, gives the gradient $N(s_z(y))$, which is continuous in $y$.
\end{proof}

\begin{lemma}\label{lem:grow}
Let $z\in X$, $q=\dev(z)$, $w=w(z)$, $N=N(z)$ and $0<t<r(z)$. Then $z_1=s_z(q+tN)$ satisfies $r(z_1)=r(z)+t$ and
$w(z_1)=w$, and $s_{z_1}$ agrees with $s_z$ on $B_z$.
\end{lemma}

\begin{proof}
Write $r=r(z)$. For $0<c<1$ consider $\varphi_c(y)=\rho(y)-c|y-q|$ on the closed ball $|y-q|\le t$, which lies in
$B_z$. It is continuous and attains its maximum. The maximum is not at $q$, since along $N$ the function $\rho$ grows
at rate $1$ by Lemma~\ref{lem:gradient} and $c|y-q|$ grows at rate $c<1$. It is not at an interior point $y\ne q$,
where $\varphi_c$ is differentiable with gradient of norm at least $1-c>0$. So it is attained at some $y_c$ with
$|y_c-q|=t$, and $\rho(y_c)\ge\varphi_c(q)+ct=r+ct$. On the other hand, by~\eqref{eq:radius},
\[
 \rho(y)\le|y-w|\le|y-q|+|q-w|=t+r\qquad(|y-q|=t),
\]
with equality in the triangle inequality only for $y=q+tN$. A limit point $y^*$ of $y_c$ as $c\to1$ has $\rho(y^*)\ge
r+t$, so $y^*=q+tN$ and $r(z_1)=\rho(q+tN)=r+t$.

The ball $B_{z_1}$ has centre $q+tN$ and radius $r+t$, so it contains $B_z$, and $s_{z_1}$ agrees with $s_z$ at $q+tN$,
hence on $B_z$. The point $w$ is at distance $r+t$ from $q+tN$. If the segment from $q+tN$ to $w$, which passes through
$q$, lifted through $z_1$, its part from $q$ to $w$ would lift through $s_{z_1}(q)=z$, which is false. So $w$ is a
nearest failure point of $z_1$, and $w(z_1)=w$.
\end{proof}

\begin{proposition}\label{prop:halfspace}
For every $z\in X$ there is a branch on the open half-space $H_z=\{y\in V: N(z)\cdot(y-w(z))>0\}$ that agrees with
$s_z$ on $B_z$. Consequently $\dev(X)$ is a union of open half-spaces, and $K=V\setminus\dev(X)$ is closed, convex and
holonomy invariant.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:grow} repeatedly, each time with $t$ equal to half the current radius. By the lemma the failure
point and the normal stay the same, so the centres are $q+T_kN$ and the radii $r+T_k$, with $T_{k+1}=T_k+(r+T_k)/2$, so
$T_k\to\infty$. The balls are nested and the branches agree on them. A point $y$ lies in the ball of centre $q+TN=
w+(r+T)N$ and radius $r+T$ if and only if $|y-w|^2<2(r+T)\,N\cdot(y-w)$, so the balls exhaust $H_z$, and the branches
glue to a branch on $H_z$. Its image contains $z$. Hence $\dev(X)$ is the union of the half-spaces $H_z$, and its
complement is the intersection of the closed half-spaces $V\setminus H_z$. Invariance holds because $\dev(X)$ is
holonomy invariant.
\end{proof}

Proposition~\ref{prop:halfspace} is the first assertion of Theorem~\ref{thm:structure} except for nonemptiness, and it
does not use compactness.

\section{The omitted set is not empty}\label{sec:nonempty}

We keep the assumptions of Section~\ref{sec:halfspace}. A \emph{half-space branch} $P$ is a pair of an open half-space
$H_P=\{y: a_P(y)>b_P\}$, with $a_P$ a nonzero linear form on $V$, and a branch $s_P$ on $H_P$; write $U_P=s_P(H_P)$. By
Proposition~\ref{prop:halfspace} the sets $U_P$ cover $X$. Say that $P$ and $Q$ \emph{meet} if $U_P\cap U_Q\ne
\emptyset$.

\begin{lemma}\label{lem:obs}
\begin{enumerate}
\item If $P,Q$ meet, then $s_P=s_Q$ on $H_P\cap H_Q$, and they glue to a branch on $H_P\cup H_Q$.
\item Meeting half-space branches do not have opposite normals (that is, $a_Q$ is not a negative multiple of $a_P$).
\item If $P,Q$ meet, then for $\lambda,\mu>0$ the half-space $\{\lambda a_P+\mu a_Q>\lambda b_P+\mu b_Q\}$ lies in
$H_P\cup H_Q$, and the restriction of the glued branch to it is a half-space branch whose image contains $U_P\cap U_Q$.
\item If $P,Q$ meet, $Q,R$ meet, and $H_P\cap H_Q\cap H_R\ne\emptyset$, then $P,R$ meet.
\item The meeting graph on half-space branches is connected.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) At $x\in U_P\cap U_Q$ both branches send $\dev(x)$ to $x$; apply Lemma~\ref{lem:agree} on the convex set
$H_P\cap H_Q$. (2) Opposite half-spaces with a common point cover $V$, and the glued branch would be a branch on $V$,
so $M$ would be complete. (3) The form $\lambda a_P+\mu a_Q$ is nonzero by (2). If $a_P(y)\le b_P$ and $a_Q(y)\le b_Q$ then $(\lambda a_P+\mu a_Q)(y)\le\lambda b_P+\mu
b_Q$; a point $x\in U_P\cap U_Q$ has $\dev(x)\in H_P\cap H_Q$, which lies in the new half-space, and the glued branch
sends it to $x$. (4) At a common point $y$ of the three half-spaces, $s_P(y)=s_Q(y)=s_R(y)$ by (1). (5) The sets $U_P$
form an open cover of the connected space $X$.
\end{proof}

\begin{lemma}\label{lem:inject}
If any two half-space branches with intersecting half-spaces meet, then $\dev$ is injective and $K\ne\emptyset$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:obs}(1) all half-space branches then agree wherever two of them are defined, so they glue to a
branch on $\dev(X)$, whose image contains every $U_P$ and is therefore $X$. So $\dev$ is injective. If $K$ were empty,
$\dev$ would be a bijective local diffeomorphism onto $V$, so $M$ would be complete.
\end{proof}

Let $W$ be the linear span of the normals $a_P$ of all half-space branches, and $m=\dim W\ge1$.

\begin{proposition}\label{prop:m13}
If $m=1$ or $m\ge3$, the hypothesis of Lemma~\ref{lem:inject} holds.
\end{proposition}

\begin{proof}
If $m=1$, all normals are multiples of one form $a$, and by Lemma~\ref{lem:obs}(2) and (5) they are all positive
multiples of the same one, say of $a$. Any finitely many half-spaces $\{a>b_i\}$ then have a common point. Given $P$ and
$Q$, join them by a chain of successively meeting branches; by Lemma~\ref{lem:obs}(4), applied along the chain at a
common point of all the half-spaces, $P$ and $Q$ meet.

Let $m\ge3$. For a half-space branch $P$ let $W_P$ be the span of the normals of the branches that meet $P$. If $P,Q$
meet and $Q,R$ meet, take $x\in U_P\cap U_Q$. For small $\epsilon>0$ the point $\dev(x)$ satisfies
$(a_Q+\epsilon a_R)(\dev(x))>b_Q+\epsilon b_R$, and the branch of Lemma~\ref{lem:obs}(3) built from $Q$ and $R$ has
$x$ in its image, so it meets $P$. Hence $a_Q+\epsilon a_R\in W_P$ and $a_Q\in W_P$, so $a_R\in W_P$. This shows
$W_Q\subset W_P$, and by symmetry and connectedness $W_P=W$ for every $P$.

Fix $P$ and $x\in U_P$. The normals of branches whose image contains $x$ span $W$ (perturb $a_P$ by the normal of any
branch meeting $P$, as above), and they are closed under positive combinations by Lemma~\ref{lem:obs}(3); so they
contain a nonempty open cone in $W$. Now let $Q$ be a branch with $H_P\cap H_Q\ne\emptyset$, and let
$P=P_0,P_1,\dots,P_k=Q$ be a chain of successively meeting branches. Since $m\ge3$, finitely many linear subspaces of
dimension at most two do not cover an open cone of $W$, so there is a branch $R$ with $x\in U_R$ whose normal $a_R$ lies
outside the spans of $a_{P_{i-1}},a_{P_i}$ for every $i$ and outside the span of $a_P,a_Q$. For each $i$ there is then a
vector $v\in V$ with $a_{P_{i-1}}(v)=a_{P_i}(v)=0$ and $a_R(v)>0$; moving from a point of $H_{P_{i-1}}\cap H_{P_i}$
along $v$ we reach a point of $H_{P_{i-1}}\cap H_{P_i}\cap H_R$. Since $R$ meets $P_0$, Lemma~\ref{lem:obs}(4) shows
inductively that $R$ meets every $P_i$, in particular $Q$. The same argument with the pair $P,Q$ gives a common point of
$H_P\cap H_Q\cap H_R$, and since $R$ meets both, $P$ and $Q$ meet.
\end{proof}

\subsection*{A plane of normals}

Let $m=2$. Let $L=V/W^\circ$, where $W^\circ$ is the subspace on which every form in $W$ vanishes, and $\Pi\colon V\to
L$ the quotient map; every half-space $H_P$ is the preimage of a half-plane in $L$. Give $W$ the Euclidean structure
induced from $V$ and identify $L$ with the plane $\R^2$ so that $W$ becomes its dual; for an angle $\theta$ put
$u_\theta=(\cos\theta,\sin\theta)$ and $v_\theta=(-\sin\theta,\cos\theta)$. After scaling, every half-space branch
has the form $\{y:u_\theta\cdot\Pi(y)>b\}$.

\emph{Labels.} The unit normal $N(z)$ of Proposition~\ref{prop:halfspace}, viewed as a form through the Euclidean
structure, lies in $W$ and depends continuously on $z$. Since $X$ is simply connected its angle lifts to a continuous
function $\alpha\colon X\to\R$. For a half-space branch $P$ and $x\in U_P$, the branch $P$ and the half-space branch
through $x$ with normal $N(x)$ meet, so by Lemma~\ref{lem:obs}(2) the angle of $P$ has exactly one representative
$\theta(P)$ in $(\alpha(x)-\pi,\alpha(x)+\pi)$. It is locally constant in $x\in U_P$, hence constant; we call it the
\emph{label} of $P$.

\begin{lemma}\label{lem:labels}
\begin{enumerate}
\item If $P,Q$ meet then $|\theta(P)-\theta(Q)|<\pi$.
\item If $|\theta(P)-\theta(Q)|<\pi$ then $P,Q$ meet.
\item The set $I$ of labels is an interval with nonempty interior.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) At a common point $x$ both labels lie within $\pi$ of $\alpha(x)$. If they differed by exactly $\pi$ the normals would be opposite, contradicting Lemma~\ref{lem:obs}(2). If they differed by more than $\pi$, the shorter arc, of length less than $\pi$,
between the two normals would contain $-N(x)$, and a positive combination as in Lemma~\ref{lem:obs}(3) would give a
branch through $x$ with normal $-N(x)$, which meets the branch with normal $N(x)$; this contradicts
Lemma~\ref{lem:obs}(2). The combinations of Lemma~\ref{lem:obs}(3) realise every label between $\theta(P)$ and
$\theta(Q)$, so the labels of branches through a given point form an interval; with Lemma~\ref{lem:obs}(5) this gives
(3), and the interior is nonempty because $m=2$.

(2) Finitely many half-spaces with labels in an interval of length less than $\pi$ have a common point: take a large multiple of
$u_\phi$, with $\phi$ the midpoint, and lift it to $V$. Join $P$ to $Q$ by a shortest chain of successively meeting
branches. If an interior member of the chain had a label that is a weak local maximum or minimum, then by (1) it and its
two neighbours would have labels in an interval of length less than $\pi$, and Lemma~\ref{lem:obs}(4) would let us
remove it. So the labels along the chain are monotone and lie between $\theta(P)$ and $\theta(Q)$, all the half-spaces
in the chain have a common point, and Lemma~\ref{lem:obs}(4) shows that $P$ and $Q$ meet.
\end{proof}

\emph{Support function.} For $\theta\in I$ let $\eta(\theta)$ be the infimum of the thresholds $b$ of half-space branches
$\{u_\theta\cdot\Pi(y)>b\}$ with label $\theta$. These branches meet pairwise by Lemma~\ref{lem:labels}(2) and so agree
on overlaps. If $\eta(\theta)=-\infty$ they would glue to a branch on $V$; so $\eta(\theta)$ is finite, and their union is a
branch $P_\theta$ on $\{u_\theta\cdot\Pi(y)>\eta(\theta)\}$. As every branch lies inside some $P_\theta$,
\begin{equation}\label{eq:K}
 K=\{y\in V:\ u_\theta\cdot\Pi(y)\le \eta(\theta)\ \text{for all }\theta\in I\}.
\end{equation}
If $\theta_1<\theta<\theta_2$ lie in $I$ with $\theta_2-\theta_1<\pi$, write $u_\theta=c_1u_{\theta_1}+c_2u_{\theta_2}$
with $c_1,c_2>0$; combining $P_{\theta_1}$ and $P_{\theta_2}$, which meet by Lemma~\ref{lem:labels}(2), as in Lemma~\ref{lem:obs}(3) gives a half-space branch through a point $x$ of $U_{P_{\theta_1}}\cap U_{P_{\theta_2}}$; its label is $\theta$, because $\theta_1$ and $\theta_2$, hence $\theta$, lie in $(\alpha(x)-\pi,\alpha(x)+\pi)$. So
\begin{equation}\label{eq:sub}
 \eta(\theta)\le c_1\eta(\theta_1)+c_2\eta(\theta_2).
\end{equation}
For interior $\theta\in I$ let
\[
 F_\theta=\{p\in L:\ u_\theta\cdot p=\eta(\theta)\ \text{and}\ u_\phi\cdot p\le \eta(\phi)\ \text{for all }\phi\in I
 \text{ with }|\phi-\theta|<\pi\}.
\]

\begin{lemma}\label{lem:support}
Each $F_\theta$ is nonempty, $\eta$ is continuous on the interior of $I$, and the union of the $F_\theta$ over $\theta$ in
a compact subinterval of the interior of $I$ is bounded.
\end{lemma}

\begin{proof}
The function $g(s)=\sqrt{1+s^2}\,\eta(\theta+\arctan s)$ is convex where defined, by~\eqref{eq:sub} applied to the
vectors $u_\theta+sv_\theta$, whose angles stay within $\pi/2$ of $\theta$; its domain is an interval with $0$ in its
interior. So $g$ is continuous at $0$, which gives continuity of $\eta$ at $\theta$, and it has a subgradient $d$ at $0$:
$g(s)\ge \eta(\theta)+sd$. The point $p=\eta(\theta)u_\theta+dv_\theta$ then satisfies $u_\phi\cdot p\le \eta(\phi)$ for
$|\phi-\theta|<\pi/2$. If it failed for some $\phi$ with $\pi/2\le|\phi-\theta|<\pi$, then~\eqref{eq:sub} with
equality at $\theta$ would give failure at every angle between $\theta$ and $\phi$, including those within $\pi/2$ of
$\theta$. So $p\in F_\theta$. For $p\in F_\theta$ and a fixed $0<\epsilon<\pi/2$ with $\theta\pm\epsilon$ interior,
the inequalities at $\theta\pm\epsilon$ read $\cos\epsilon\,\eta(\theta)\pm\sin\epsilon\,v_\theta\cdot p\le
\eta(\theta\pm\epsilon)$; with continuity of $\eta$ this bounds $p$ uniformly for $\theta$ in a compact subinterval.
\end{proof}

\begin{proposition}\label{prop:short}
If the length of $I$ is at most $\pi$, the hypothesis of Lemma~\ref{lem:inject} holds.
\end{proposition}

\begin{proof}
For interior $\theta$ every label is within $\pi$ of $\theta$, so a point of $F_\theta$ satisfies every inequality
in~\eqref{eq:K}; its preimage in $V$ lies in $K$. Two branches whose labels differ by less than $\pi$ meet by
Lemma~\ref{lem:labels}(2). Labels differing by exactly $\pi$ can only be the two endpoints $a$ and $a+\pi$; the
corresponding half-spaces lie in $\{u_a\cdot\Pi(y)>\eta(a)\}$ and $\{u_a\cdot\Pi(y)<-\eta(a+\pi)\}$, which are disjoint because
a point of $K$ gives $-\eta(a+\pi)\le u_a\cdot\Pi(y)\le \eta(a)$.
\end{proof}

\subsection*{Compactness}

\begin{proposition}\label{prop:long}
If $M$ is compact and $I$ has length greater than $\pi$, then $K=\Pi^{-1}(p)$ for a point $p\in L$; in particular $K$
is a nonempty affine subspace of codimension two.
\end{proposition}

\begin{proof}
A deck transformation $\gamma$ maps a half-space branch $P$ to the half-space branch $\gamma P$ on $h(\gamma)H_P$
with branch $\gamma\circ s_P\circ h(\gamma)^{-1}$. So the set of normals is invariant under the inverse transpose of
the linear holonomy, $W$ and $W^\circ$ are invariant, and $h(\gamma)$ induces an affine map $T_\gamma z=Az+b$ of $L$.
Let $\Gamma$ be the subgroup of deck transformations for which $\det A>0$; it has index at most two, so there is a
compact set $C\subset X$ with $\Gamma C=X$, and $\alpha$ and $\Pi\circ\dev$ are bounded on $C$.

For $\gamma\in\Gamma$ the map $u\mapsto A^{-T}u/|A^{-T}u|$ is an orientation-preserving homeomorphism of the circle of
unit normals, and commutes with $u\mapsto-u$; let $f\colon\R\to\R$ be a lift, so $f$ is increasing and
$f(\theta+\pi)=f(\theta)+\pi$. Choose the lift with $\theta(\gamma P)=f(\theta(P))$ for one branch $P$. If $Q$ meets
$P$, then $\theta(\gamma Q)$ and $f(\theta(Q))$ agree modulo $2\pi$ and both lie within $\pi$ of $\theta(\gamma P)$, by
Lemma~\ref{lem:labels}(1) and because $f$ preserves differences of less than $\pi$; so they are equal. By
connectedness $\theta(\gamma Q)=f(\theta(Q))$ for every $Q$, and $f(I)=I$. Transforming the inequalities, with
$\lambda(\theta)=1/|A^{-T}u_\theta|$,
\begin{equation}\label{eq:equiv}
 \eta(f(\theta))=\lambda(\theta)\eta(\theta)+u_{f(\theta)}\cdot b,\qquad T_\gamma F_\theta=F_{f(\theta)}\quad(\theta\text{ interior}).
\end{equation}

Choose an interior label $\theta_0$: if $I$ has a finite endpoint $a$, let $\theta_0$ be the point at distance $\pi$
from $a$ inside $I$; otherwise let $\theta_0$ be arbitrary. In the first case every $f$ fixes $a$, since $f$ is an
increasing bijection of $I$, and hence fixes $\theta_0=a\pm\pi$. Fix $p\in F_{\theta_0}$.

\emph{Boundedness.} Let $\psi\in I$, let $x_j\in U_{P_\psi}$ and $\gamma_j\in\Gamma$ with $\gamma_jx_j\in C$, and let
$f_j,T_j$ belong to $\gamma_j$. Then the points $T_jp$ are bounded. In the first case $T_jp\in F_{\theta_0}$, a bounded
set by Lemma~\ref{lem:support}. In the second, $f_j(\psi)$ is the label of $\gamma_jP_\psi$, whose image contains
$\gamma_jx_j\in C$, so it lies within $\pi$ of $\alpha(\gamma_jx_j)$ and is bounded; with $k$ an integer such that
$|\theta_0-\psi|<k\pi$, monotonicity and $f_j(t+\pi)=f_j(t)+\pi$ give $|f_j(\theta_0)-f_j(\psi)|<k\pi$, so
$f_j(\theta_0)$ stays in a compact subinterval of $I=\R$, and $T_jp\in F_{f_j(\theta_0)}$ is bounded by
Lemma~\ref{lem:support}.

\emph{Every interior supporting line passes through $p$.} Let $\psi$ be interior, $q\in F_\psi$, and suppose $u_\psi\cdot
p\ne \eta(\psi)$. For $j\ge2$ let $\epsilon_j=\pm1/j$, with the sign of $\eta(\psi)-u_\psi\cdot p$, and $z_j=q+\epsilon_j(q-p)$. Then
$u_\psi\cdot z_j>\eta(\psi)$, so there is $x_j\in U_{P_\psi}$ with $\Pi\dev(x_j)=z_j$. Choose $\gamma_j\in\Gamma$ with
$y_j=\gamma_jx_j\in C$ and pass to a subsequence with $y_j\to y$. Since $q=(z_j+\epsilon_jp)/(1+\epsilon_j)$ and
$T_j$ is affine,
\[
 T_jq=\frac{\Pi\dev(y_j)+\epsilon_jT_jp}{1+\epsilon_j}\longrightarrow\Pi\dev(y),
\]
by the boundedness just shown. Take a half-space branch $R$ whose image contains $y$, with label $\phi$. For large $j$
its image contains $y_j$, so $R$ meets $\gamma_jP_\psi$ and $|\phi-f_j(\psi)|<\pi$. As $T_jq\in F_{f_j(\psi)}$ by
\eqref{eq:equiv}, we get $u_\phi\cdot T_jq\le \eta(\phi)$, and in the limit $u_\phi\cdot\Pi\dev(y)\le \eta(\phi)$. But
$y\in U_R$ gives $u_\phi\cdot\Pi\dev(y)>\eta(\phi)$. This contradiction shows $u_\psi\cdot p=\eta(\psi)$ for every interior
$\psi$.

\emph{Conclusion.} For interior $\theta$, a point of $F_\theta$ differs from $p$ by a vector orthogonal to $u_\theta$
that pairs nonpositively with $u_{\theta\pm\epsilon}$, so it equals $p$; hence $p$ satisfies the inequalities
of~\eqref{eq:K} at interior labels with equality, and at an endpoint in $I$ by the definition of $F_\theta$ for a nearby
interior $\theta$. If $y\in K$ and $e=\Pi(y)-p\ne0$, then an open interval of angles longer than $\pi$ contains some
$\theta$ with $u_\theta\cdot e>0$, contradicting~\eqref{eq:K}. So $K=\Pi^{-1}(p)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:structure}]
Proposition~\ref{prop:halfspace} gives closedness, convexity and invariance. If $m\ne2$, or $m=2$ and $I$ has length
at most $\pi$, Propositions~\ref{prop:m13} and~\ref{prop:short} with Lemma~\ref{lem:inject} show that $\dev$ is
injective and $K\ne\emptyset$. In the remaining case Proposition~\ref{prop:long} shows that $K$ is a nonempty affine
subspace of codimension two. So $K\ne\emptyset$ always, and if $\dev$ is not injective we are in the last case.
\end{proof}

\section{Euler characteristic}

\begin{proposition}\label{prop:convex}
Let $M$ be a closed affine manifold and $K\subset V$ a nonempty convex set with $h(\gamma)K=K$ for every $\gamma\in
\pi_1(M)$ and $\dev(X)\cap K=\emptyset$. Then $\chi(M)=0$.
\end{proposition}

\begin{proof}
For $z\in X$ and $k\in K$ let $X_k(z)=(d\dev_z)^{-1}(\dev(z)-k)$, a nonzero vector since $\dev(z)\notin K$. For a deck
transformation $\gamma$, the relation $\dev\circ\gamma=h(\gamma)\circ\dev$ gives $d\gamma_zX_k(z)=X_{h(\gamma)k}(\gamma
z)$. Cover $M$ by evenly covered open sets $U_1,\dots,U_m$, choose a sheet over each $U_i$ and a point $k_i\in K$, let
$Y_i$ be the vector field on $U_i$ that lifts to $X_{k_i}$ on the chosen sheet, and put $Y=\sum_i\psi_iY_i$ for a smooth
subordinate partition of unity, with $\psi_iY_i$ read as zero outside $U_i$. At a point $x$ with a lift $z$, each
$Y_i(x)$ with $\psi_i(x)>0$ lifts to $X_{k_i'}(z)$ with $k_i'=h(\gamma_i)k_i\in K$ for a suitable $\gamma_i$, so $Y(x)$
lifts to $(d\dev_z)^{-1}\bigl(\dev(z)-\sum_i\psi_i(x)k_i'\bigr)$, the sum over those $i$. The point $\sum_i\psi_i(x)k_i'$
lies in $K$ by convexity, so it differs from $\dev(z)$ and $Y(x)\ne0$. The smooth field $Y$ has no zeros, and
$\chi(M)=0$ by the Poincar\'e--Hopf theorem, which needs no orientability.
\end{proof}

\begin{proof}[Proof of Corollaries~\ref{cor:onto} and~\ref{cor:chi}]
If the developing map is onto, $K$ is empty, so $M$ is complete by Theorem~\ref{thm:structure}. For
Corollary~\ref{cor:chi}, a complete $M$ has $\chi(M)=0$ by Kostant and Sullivan~\cite{KS75}, and otherwise
Theorem~\ref{thm:structure} and Proposition~\ref{prop:convex} apply. The second form is the contrapositive.
\end{proof}

\section{Balanced nearest failures}\label{sec:balanced}

We now prove Theorem~\ref{thm:balanced}; $M$ is closed and $\chi(M)\ne0$. Here the metric is a continuous Riemannian
metric $g$ on $M$, and for $x\in M$, a lift $z$ and $q=\dev(z)$ we identify $T_xM$ with $V$ through $d\dev_z$. Let
$E=\{v\in TM:\text{the geodesic with initial velocity }v\text{ is defined on }[0,1]\}$, the domain of the exponential
map, which is open in $TM$ by continuous dependence on initial data; $E_x=E\cap T_xM$ corresponds to $E_z-q$.

\begin{definition}\label{def:failure}
For $x\in M$ let $r_x=\sup\{r>0:\{v\in T_xM:|v|_{g_x}<r\}\subset E_x\}\in(0,\infty]$. If $r_x<\infty$, the set of
\emph{nearest failure directions} is $C_x=\{u\in T_xM:|u|_{g_x}=1,\ r_xu\notin E_x\}$.
\end{definition}

For $r_x<\infty$ the set $C_x$ is compact and nonempty: if the whole sphere of radius $r_x$ lay in the open set $E_x$,
a slightly larger ball would. The branch $s_z$ is defined on the ellipsoid $B_x=q+\{|v|_{g_x}<r_x\}$, and
Lemmas~\ref{lem:fail} and~\ref{lem:chord} hold with $B_z$ replaced by $B_x$, with the same proofs, since $B_x$ is
strictly convex, so the open chord between two points of its boundary lies in $B_x$. On the Hopf manifold with the invariant metric $g_x(v,v)=|v|^2/|x|^2$ one finds $r_x=1$ and $C_x=\{-x\}$.

\textbf{Step 1: every radius is finite.} If $r_x=\infty$ then $E_z=V$ and $M$ is complete by Lemma~\ref{lem:open},
so $\chi(M)=0$ by Kostant and Sullivan~\cite{KS75}, which is excluded. So $0<r_x<\infty$ and $C_x\ne\emptyset$ for
every $x$.

\textbf{Step 2: continuity.} We claim that $x\mapsto r_x$ is continuous and that $\{(x,u):u\in C_x\}$ is closed in
$TM$. For lower semicontinuity, fix $0<r<r_x$. The compact set $\{v\in T_xM:|v|_{g_x}\le r\}$ lies in the open set $E$,
so in a local trivialisation $TM|_U\cong U\times\R^n$ a product $U'\times\{|v|_{g_x}<r+\epsilon\}$ lies in $E$ by the
tube lemma; as $g$ is continuous, $\{|v|_{g_{x'}}<r\}\subset\{|v|_{g_x}<r+\epsilon\}$ for $x'$ near $x$, so
$r_{x'}\ge r$. For upper semicontinuity, fix $u\in C_x$ and $w=q+r_xu$. Let $\sigma$ be the local section of $p$
through $z$, on a neighbourhood of $x$ so small that its image lies in $s_z(B_x)$, and for $x'$ there put
$z'=\sigma(x')$ and $q'=\dev(z')\in B_x$. If $s_{z'}$ were defined on an ellipsoid $q'+\{|v|_{g_{x'}}<r'\}$ containing
$w$, it would agree with $s_z$ on its convex intersection with $B_x$, and its restriction to a small ball about $w$
would contradict Lemma~\ref{lem:fail}. Hence $r_{x'}\le|w-q'|_{g_{x'}}$, computed through $d\dev_{z'}$, and the right
side tends to $r_x$ as $x'\to x$. Finally, if $(x_j,u_j)\to(x,u)$ with $u_j\in C_{x_j}$, then $r_{x_j}u_j\to r_xu$
lies in the closed set $TM\setminus E$, so $u\in C_x$. With the compactness of nearby unit spheres this gives: for
every open $N\supset C_x$ in the unit sphere bundle, $C_{x'}\subset N$ for $x'$ close to $x$.

\textbf{Step 3: if zero is never in the convex hull, $\chi(M)=0$.} Suppose the convex hull $K_x$ of $C_x$ misses zero
for every $x$. It is compact, as the image of a compact set under $(u_0,\dots,u_n,\lambda)\mapsto\sum\lambda_iu_i$. If
$y$ is its point closest to zero for $g_x$, the covector $\phi_x=g_x(y,\cdot)$ satisfies $\phi_x(u)\ge|y|^2>0$ on
$K_x$, since $2g_x(y,u-y)\ge0$ is the derivative of $|y+t(u-y)|^2$ at $t=0$. Extend $\phi_x$ with constant coefficients
in a chart; by Step~2 it stays positive on $C_{x'}$ for $x'$ in a neighbourhood $U_x$. Take a finite cover by such sets
with covectors $\phi_i$ and a smooth subordinate partition of unity $\psi_i$, and put $\omega=\sum\psi_i\phi_i$. At
each point every $\phi_i$ with $\psi_i>0$ is positive on the nonempty set $C_{x'}$, so $\omega\ne0$. The form $\omega$
is smooth, and its dual for a smooth Riemannian metric is a nowhere-vanishing vector field, so $\chi(M)=0$ by the
Poincar\'e--Hopf theorem, a contradiction.

\textbf{Step 4: a balanced configuration.} By Step~3 some $x$ has $0\in K_x$. Write $0=\sum_{i=0}^k\lambda_iu_i$ with
$u_i\in C_x$, all $\lambda_i>0$, $\sum\lambda_i=1$ and $k$ minimal. An affine relation $\sum\mu_iu_i=0$, $\sum\mu_i=0$,
with some $\mu_i>0$ would let us replace $\lambda$ by $\lambda-\tau\mu$, with $\tau>0$ the first value at which a
coefficient vanishes, and shorten the combination; so the $u_i$ are affinely independent, and $1\le k\le n$. This is
part~(1). For $i\ne j$ the points $q+r_xu_i$ and $q+r_xu_j$ are distinct nearest failure points of $B_x$, so part~(2)
is Lemma~\ref{lem:chord}. For part~(3), put $G_{ij}=g_x(u_i,u_j)$. If $G_{ij}>-1/k$ for all $i\ne j$, then
\[
 0=\Bigl|\sum_i\lambda_iu_i\Bigr|^2=\sum_i\lambda_i^2+\sum_{i\ne j}\lambda_i\lambda_jG_{ij}
 >\Bigl(1+\frac1k\Bigr)\sum_i\lambda_i^2-\frac1k\ge0,
\]
where the last step is $\sum_i\lambda_i^2\ge1/(k+1)$ by Cauchy--Schwarz. So some $G_{ij}\le-1/k\le-1/n$. This is a
form of Jung's theorem~\cite{Jun01}; we include the short proof. \qed

\section{Examples}

\begin{example}[the omitted set can be a half-space or a line]\label{ex:halfspace}
Let $n\ge2$, $\Omega=\{x\in\R^n:x_1>0\}$, and let $\Gamma$ be generated by $x\mapsto(2x_1,x_2,\dots,x_n)$ and the
translations by $e_2,\dots,e_n$. Then $M=\Omega/\Gamma$ is a torus, $\dev$ is the inclusion, and every line meets
$\Omega$ in a ray, in all of the line, or not at all; so $M$ is one-sided, and $K$ is the closed half-space $x_1\le0$.
The holonomy has no fixed point, so $M$ is not radiant. Similarly, the product of the Hopf manifold of
Example~\ref{ex:hopf} with the circle $\R/\Z$ develops onto $(\R^n\setminus\{0\})\times\R$, is one-sided because every
line meets the line $\{0\}\times\R$ in at most one point or lies in it, and its holonomy, generated by $(x,t)\mapsto
(2x,t)$ and $(x,t)\mapsto(x,t+1)$, has no fixed point. Here $K=\{0\}\times\R$.
\end{example}

\begin{example}[a noninjective developing map]\label{ex:noninjective}
Let $X=\R^2$ with coordinates $(s,\vartheta)$ and $\dev(s,\vartheta)=e^s(\cos\vartheta,\sin\vartheta)$, the universal
covering of $\R^2\setminus\{0\}$. Let $\Gamma$ be generated by $(s,\vartheta)\mapsto(s+\log 2,\vartheta)$ and
$(s,\vartheta)\mapsto(s,\vartheta+c)$ with $c>0$; their holonomies are $x\mapsto 2x$ and the rotation by $c$. Then
$X/\Gamma$ is a torus with an affine structure whose developing map is not injective; for $c=2\pi$ it is a Hopf
surface, so the two-dimensional case of Example~\ref{ex:hopf} is of this kind. Since
$\dev$ is a covering onto $\R^2\setminus\{0\}$, each maximal geodesic develops onto a component of a line minus the
origin, so $M$ is one-sided, and $K=\{0\}$, of codimension two, as Theorem~\ref{thm:structure} requires.
\end{example}

\begin{example}[compactness is needed]\label{ex:noncompact}
Take separate copies of the seven open half-planes
\[
 x>0,\quad y>0,\quad x<0,\quad y<0,\quad x>1,\quad y>1,\quad x<1
\]
of $\R^2$, in this order, and identify each copy with the next along their whole intersection by the identity. Copies
exactly two steps apart have disjoint domains, so a point lies in no three consecutive copies, and an identification class consists of one point or of two points in
consecutive copies. The quotient $S$ is a connected Hausdorff surface, each copy embeds as an open chart, and the
coordinate projection $S\to\R^2$ is a local diffeomorphism; its composition with the universal covering of $S$ is a
developing map. It is onto, since
the first and last half-planes cover $\R^2$, and it is not injective, since the first and last charts have distinct
points over $(1/2,0)$. Every geodesic can follow a ray forever inside the half-plane where it starts, so $S$ is
one-sided. It is not complete, since $\dev$ is not a diffeomorphism. So Corollary~\ref{cor:onto} fails for noncompact
manifolds; in the proof, the labels of Section~\ref{sec:nonempty} run over an interval longer than $\pi$ and the
supporting lines do not pass through one point.
\end{example}

\begin{example}[one-sidedness is not necessary]\label{ex:quadrant}
Let $\Omega=\{(x_1,x_2):x_1,x_2>0\}$ and let $\Gamma$ be generated by $(x_1,x_2)\mapsto(2x_1,x_2)$ and
$(x_1,x_2)\mapsto(x_1,2x_2)$. Then $M=\Omega/\Gamma$ is a torus. The segment $t\mapsto(t,1-t)$, $0<t<1$, is a component
of a line meeting $\Omega$, so it is a geodesic of $M$ that fails at both ends. With the invariant metric
$g=dx_1^2/x_1^2+dx_2^2/x_2^2$ one finds $r_x=1$ and $C_x=\{-x_1e_1,-x_2e_2\}$ at every point, whose convex hull misses
zero: so the balanced configuration of Theorem~\ref{thm:balanced} is strictly stronger than the existence of a doubly
failing geodesic.
\end{example}

When $\dev$ is a covering onto its image $\Omega$, the maximal geodesics develop onto the components of the
intersections of lines with $\Omega$, so $M$ is one-sided exactly when no line meets $\Omega$ in a bounded component,
that is, when $V\setminus\Omega$ is convex. Theorem~\ref{thm:structure} says that for closed manifolds this
convexity holds without the covering hypothesis.

\begin{question}
Which closed convex sets occur as the omitted set $K$ of an incomplete one-sided closed affine manifold? The examples
above give a point, a line, a half-space, and in the noninjective case the theorem allows only affine subspaces of
codimension two.
\end{question}

\section*{Acknowledgement and use of AI}
The author used AI tools in this work. OpenAI's Codex (GPT-6.3-Astra) found the theorems and their proofs, in two
rounds: Theorem~\ref{thm:balanced} and the balanced-configuration argument first, and Theorem~\ref{thm:structure} in
answer to a question left open in an earlier draft. Anthropic's Claude (Opus~5.5) checked the proofs line by line,
searched the literature and wrote the text. Claude Fable, run separately, checked the proofs of this paper and of the
earlier draft, and separate Codex sessions refereed both; their findings are incorporated. The author is responsible for the
content.

\end{document}